\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,array,ragged2e,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\definecolor{forest}{HTML}{205C4B}
\definecolor{mutedblue}{HTML}{456C89}
\definecolor{ochre}{HTML}{A66E32}
\definecolor{papergray}{HTML}{EEF3EE}
\hypersetup{colorlinks=true,linkcolor=forest,citecolor=forest,urlcolor=mutedblue,pdftitle={Mathematical Difficulty in the Age of AI},pdfauthor={Wang Mite}}
\newcolumntype{Y}{>{\RaggedRight\arraybackslash}X}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}\newtheorem{definition}{Definition}
\theoremstyle{remark}\newtheorem{remark}{Remark}

\newcommand{\budget}{\mathbf{B}}
\newcommand{\cost}{\mathbf{W}}

\title{\textbf{Mathematical Difficulty in the Age of AI:}\protect\\[3pt] Structural Insight, Theoretical Compression,\\ and Computational Limits}
\author{Wang Mite\\\small Independent researcher, Mandolin Maths Base}
\date{10 December 2026\quad (v1.0)}
\begin{document}
\maketitle
\begin{abstract}
The availability of AI-generated mathematical proofs does not by itself determine which mathematical objectives can be attained under realistic resource budgets. We propose a task-centred framework that distinguishes the precision and scope of an objective, the certificate required to establish it, the mathematical route used to obtain the certificate, and the resources consumed in discovery, production and verification. A certificate-transfer inequality relates nested objectives without equating the uncertainty of an answer with the cost of certifying it. Relative compression gains are defined against explicit accounting conventions; an elementary sampling identity shows why reducing a candidate set need not reduce search work. Exact classical Ramsey numbers provide the principal case study, contrasted with asymptotic Ramsey results, other AI-assisted constructions, and the independently checked formal proof of the Riemann hypothesis announced in November 2026. A reproducible census of labelled graphs illustrates the difference between valid structural pruning, residual search and direct theoretical exclusion. We propose a contribution profile for structural insight, four prospective empirical hypotheses and a dated forecast register. The contribution is a methodological synthesis with auditable mathematical examples, not new Ramsey bounds, a universal complexity lower bound, or a statistically validated measure of mathematical intelligence.
\end{abstract}

\section{Introduction and scope}
The rapid progress of mathematical AI makes it tempting to equate increasingly powerful inference with the imminent disappearance of longstanding mathematical problems. This inference overlooks several different kinds of difficulty. A question may be hard because an appropriate argument has not been recognized, because a promising argument requires extensive development, or because the work remaining after known reductions exceeds feasible computational resources. These situations need not respond equally to increased reasoning capability.

On 20 November 2026, Levent Alp\"oge announced a Lean proof of the Riemann hypothesis (RH), obtained with Claude, together with generalized RH for Dirichlet $L$-functions. The Lean FRO and Mathlib Initiative issued a statement affirming the intended RH statement and its formal proof; independent verification records also report successful checks of the five stated theorems \cite{lean,rubin}. Human-readable reconstructions and institutional evaluation constitute separate evidence. In contrast, the exact values of several small classical Ramsey numbers remain unresolved in the dated reference literature \cite{radz,ang310,ang55}. These examples do not establish a mathematical ranking of RH against a particular Ramsey problem. They motivate asking what type of obstacle a research method confronts and how the obstacle changes when AI is introduced.

This article develops the argument of an earlier illustrated essay \cite{site}. Its distinctive unit of analysis is not a mathematical field, a model's examination score, or the mere number of proved statements, but a dated research task with an explicit acceptance criterion. Its contributions are: (i) a common task--certificate--route--budget representation, with an objective-transfer inequality and a distinction between absolute ambiguity and certification cost; (ii) a relative compression ledger that distinguishes theoretical reduction from execution optimization, including a sampling-cost example and an actual small graph census; (iii) a documented structural-contribution profile, separating validity, novelty, attribution and transferable leverage; and (iv) a prospective comparison protocol with four hypotheses and a fixed baseline register for the earlier public forecasts. The elementary propositions make the framework precise; no priority is claimed for their standard mathematical ingredients. Relevant precedents include proof complexity \cite{cook,pudlak}, mathematical understanding \cite{thurston}, and recent work on structural mathematical discovery and machine reasoning \cite{bark,liu,ask}. Section~\ref{sec:related} explains how the present task-level synthesis differs from these complementary perspectives.

\paragraph{Scope and evidence.} This is a selective, case-based methodological survey, not a systematic census of all AI-assisted mathematics. The factual observation date and forecast baseline are 10 December 2026. Claims of discovery, released proofs, independently checked proofs, and institutional recognition are treated separately. Bibliographic evidence is used for the large published computations; the small census in Section~\ref{sec:pilot} is newly reproduced for this article. The accompanying source audit distinguishes primary texts and abstracts, independently reported results, and records whose primary documents were not directly retrievable. External proof validation is reported as such, rather than represented as an independent replay performed in this study. The absence of a documented use of generative AI is not evidence that none occurred.

\section{A multidimensional account of difficulty}
\subsection{Research tasks and bottlenecks}
A mathematical task $T$ specifies a proposition or objective and an acceptance criterion: e.g., a new lower bound, an exact value, an asymptotic theorem, or a proof of a conjecture. The same statement can present different difficulties under different representations or admissible methods. We distinguish six dimensions of production, and two downstream dimensions (Table~\ref{tab:dimensions}). They are overlapping descriptions, not an orthogonal numerical scale.

\begin{table}[!htbp]
\centering\small
\caption{Analytical dimensions of mathematical research.}\label{tab:dimensions}
\begin{tabularx}{\linewidth}{@{}p{.25\linewidth}YY@{}}
\toprule
Dimension & Main obstacle & Example of AI-assisted response \\
\midrule
Knowledge breadth & Access to relevant results across fields & Retrieval, synthesis and analogy \\
Reasoning depth & Long chains of dependent lemmas & Proof development and checking \\
Exploration breadth & Many possible research strategies & Branching experiments, failure analysis \\
Structural insight & Lack of a useful invariant, representation or mechanism & Reframing, new constructions, generalization \\
Computational complexity & Work or certificate size for a specified method & Better algorithms, reductions, proof systems \\
Physical resources & Available time, energy, memory and compute & Resource allocation and efficiency \\
\midrule
Verification & Soundness, faithful statement and dependencies & Formal checking, independent replication \\
Understanding & Explanatory organization and transferability & Exposition, compression, conceptual reconstruction \\
\bottomrule
\end{tabularx}
\end{table}

The finite availability of resources is a physical constraint; the magnitude of work required to achieve a mathematical objective is method-dependent. A limit on current hardware is therefore not a lower bound on the resources needed by every possible algorithm or proof. Conversely, knowledge of a correct algorithm does not entail the ability to run it to completion.

\subsection{Resource-aware feasibility}
Let a route $m$ be a specified mathematical reduction together with its proposed discovery, construction and verification procedures. For an explicitly stated accounting convention, record
\[
\cost(T,m)=(w_{\rm find},w_{\rm produce},w_{\rm verify};\,t,M,E),
\]
where the first three entries are cumulative computational work in a common unit, $t$ is elapsed time, $M$ is peak memory, and $E$ is energy. If these phases are all measured, write $W=w_{\rm find}+w_{\rm produce}+w_{\rm verify}$. The three work phases must be disjoint for their sum to be meaningful; for instance, failed searches count in discovery and the final independent check counts in verification. Human labor, external library construction, hardware, parallelism, software versions and prior knowledge should be recorded separately whenever available. Unknown measurements are not zero. The feasibility relation $\cost(T,m)\preceq\budget$ refers only to the measured resource dimensions and stated limits. It is not an intrinsic complexity function of a single proposition.

For a family of tasks $\mathcal T$ and a declared class of admissible methods $\mathcal M$, improvements can come from increasing budgets, improving execution, enlarging $\mathcal M$, or discovering a route within it. No observed failure of a finite research campaign proves that all routes exceed the budget. Even a complexity lower bound is meaningful only for its specified input family, computational model, and permitted procedures.

\subsection{A common representation: objective, certificate, route and budget}\label{sec:unified}
Fix a mathematical context $\mathcal K$ (definitions, permissible assumptions, trusted proof infrastructure and dated prior results). Represent a task by an instance $x$, a requested objective $o$, and an acceptance rule $\mathcal A_{x,o}$ on evidence packages. Write $\mathcal C(T)=\{c:\mathcal A_{x,o}(c)=1\}$ for the acceptable certificates for $T=(\mathcal K,x,o,\mathcal A_{x,o})$. This is an abstract acceptance relation; it need not be an effectively decidable predicate for every informal research objective. For formal proof tasks the rule can instead specify a proof checker, a target statement and allowed dependencies. A certificate may be a mathematical argument, an explicit witness with a correctness check, or an appropriately verified computational proof. The context specifies whether a statement is new or whether rediscovery and formalization are the intended outcomes.

A research policy $\pi$ includes its methods, model and tool versions, access to humans and libraries, and stopping convention. For a budget vector $\budget$, define the success function
\[
 p_\pi(T;\budget)=\Pr\{\text{an accepted certificate for $T$ is delivered within }\budget\}.
\]
The probability refers to a stated distribution of seeds, task instances (if a family is sampled), or other declared sources of variation; for a deterministic single run it is an indicator. A budget bounds the entire charged run, including unsuccessful exploration and the agreed validation step. With a declared class $\Pi$ of permitted policies, define the attainable success envelope
\[
 p^*_{\Pi}(T;\budget)=\sup_{\pi\in\Pi}p_\pi(T;\budget).
\]
The envelope is a conceptual comparison, not a claim that it is computable or that an observed policy attains it. A task with no tested route is not thereby infeasible. For a fixed finite instance an answer might be hard-coded into a program; consequently meaningful algorithmic or proof-complexity lower bounds must specify a uniform input family, trusted information, and a computational or proof model. A hard-coded answer is not automatically an acceptable certificate.

\begin{definition}[Certified objective transfer]\label{def:transfer}
For two tasks in a fixed context, $T_f$ transfers to $T_c$ with overhead $\boldsymbol\delta\succeq0$ if a specified procedure maps every accepted certificate for $T_f$ to an accepted certificate for $T_c$, with additional charged resources bounded by $\boldsymbol\delta$. The budget model must permit concatenating the two procedures with total resources at most the sum of their separate bounds (for peak memory this is a conservative bound). All transformation and additional checking costs are included.
\end{definition}
\begin{proposition}[Budgeted objective refinement]\label{prop:transfer}
Suppose $T_f$ transfers to $T_c$ with overhead $\boldsymbol\delta$, and $\Pi_c$ contains the policies obtained by appending this transfer to each policy in $\Pi_f$, allowing the fine stage to run within its original budget and preserving its distribution of random inputs. Then
\[
 p^*_{\Pi_c}(T_c;\budget+\boldsymbol\delta)\ge p^*_{\Pi_f}(T_f;\budget).
\]
For deterministic work-minimization with a common scalar accounting convention, if $w_f^*$ and $w_c^*$ are the infimal costs among accepted runs in the corresponding policy classes, then $w_c^*\le w_f^*+\delta$ whenever $w_f^*$ is finite.
\end{proposition}
\begin{proof}
For each fine policy, append the specified certificate transfer whenever an accepted fine certificate is delivered within the budget. On every such run the composed policy delivers a coarse certificate within the enlarged budget. This gives a probability inequality for each fine policy; take suprema. In the deterministic case every accepted fine run of cost $w$ provides a coarse run of cost at most $w+\delta$. Take the infimum over such fine runs.
\end{proof}

The result is elementary but useful: a stronger requested conclusion, a more demanding acceptance rule and a more expensive method are not the same notion. With negligible overhead and genuinely nested objectives, the inclusive success inequality is a consequence of the definition, not empirical evidence of AI's relative difficulty. Exact determination at a fixed index may transfer to a weaker numerical bound at that index; it need not transfer to a uniform asymptotic theorem. Independently, better execution, new reductions, new proof systems, and additional hardware change the attainable envelope in different ways. When structural insight is documented as a new certified representation or transfer procedure, its effect can be tested through the changed set of admissible routes and the resulting cost and success profiles, rather than inferred from the length of the final proof. This representation ties together the four dimensions of objective precision, insight, compression and physical feasibility without pretending they have a common numerical unit.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex, node distance=7mm]
\node[draw=mutedblue,rounded corners,fill=mutedblue!7,text width=30mm,align=center,minimum height=15mm] (obj) {Objective\\$T$ and context $\mathcal K$};
\node[draw=forest,rounded corners,fill=papergray,text width=35mm,align=center,minimum height=15mm,right=of obj] (cert) {Acceptance rule\\$\mathcal C(T)$};
\node[draw=ochre,rounded corners,fill=ochre!8,text width=35mm,align=center,minimum height=15mm,right=of cert] (route) {Research policy\\$\pi\in\Pi$};
\node[draw=forest,rounded corners,fill=papergray,text width=35mm,align=center,minimum height=15mm,below=of cert] (cost) {Measured resources\\$\budget$, $\cost$};
\node[draw=mutedblue,rounded corners,fill=mutedblue!7,text width=35mm,align=center,minimum height=15mm,below=of route] (out) {Accepted outcome\\$p_\pi(T;\budget)$};
\draw[->,thick] (obj)--(cert);\draw[->,thick] (cert)--(route);\draw[->,thick] (route)--(out);\draw[->,thick] (cost)--(out);\draw[->,dashed,mutedblue] (route.south west)--(cost.north east);
\end{tikzpicture}
\caption{The common unit of comparison. Insight changes available policies or their reductions; the acceptance rule determines what counts as progress. A certificate is not an estimate of its own discovery cost.}\label{fig:unified}
\end{figure}

\section{The precision of a mathematical objective}\label{sec:precision}
\subsection{The object is not the task}
One mathematical object may generate several tasks with quite different acceptance criteria. A theorem about the growth of a sequence need not compute any particular term. A uniform upper bound may be powerful without locating an extremal integer. A numerical improvement to a particular upper bound, on the other hand, may itself require a complete finite exclusion. We therefore distinguish the requested information from both the domain and the method of proof (Table~\ref{tab:precision}). The categories are not a ranking of intellectual difficulty; they are not even a total order under logical implication. An exact value at a single index does not imply an asymptotic law for a sequence.

\begin{table}[!htbp]
\centering\small
\caption{Four objective types in Ramsey theory. Similar distinctions occur in coding, packing and extremal problems.}\label{tab:precision}
\begin{tabularx}{\linewidth}{@{}p{.20\linewidth}YY@{}}
\toprule
Objective & Example of accepted output & Typical residual obligation \\
\midrule
Asymptotic property & $R(k,\ell+1)/R(k,\ell)\to1$ for fixed $k$ & Uniform control for sufficiently large indices \\
General bound & $R(k,k)\le (4-\epsilon)^k$ & A theorem applying throughout a parameter family \\
Specific numerical bound & $R(3,10)\le41$ & Exclusion at a specified order, possibly with extensive computation \\
Exact value & $R(s,t)=r$ & Both an $(r-1)$-vertex witness (or equivalent existence theorem) and universal exclusion at $r$ \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Absolute versus relative uncertainty}
For an integer-valued unknown $a$, certified real bounds $L\le a\le U$ determine a candidate set
\[
S(L,U)=\{z\in\mathbb Z:\lceil L\rceil\le z\le\lfloor U\rfloor\},\quad
K=\max\{0,\lfloor U\rfloor-\lceil L\rceil+1\}.
\]
When the bounds are consistent, $K\ge1$; the bounds alone determine the integer precisely when $K=1$. Other evidence may, of course, determine it before these displayed bounds have been tightened. For $L>0$, use relative width $\rho=(U-L)/L$ and residual ambiguity $h=\log_2 K$. The latter counts the bits needed to distinguish possible values in a worst-case encoding (before rounding); it is not Shannon entropy without a probability distribution, nor a measure of the cost of establishing the answer. A relative width tending to zero does not imply that $K$ tends to one.

\begin{proposition}[Asymptotic information does not determine exact terms]\label{prop:precision}
The conditions $a_n\sim n^2$ and $a_{n+1}/a_n\to1$ are compatible with every independently chosen binary sequence $(\eta_n)$ through $a_n=n^2+\eta_n$. Each such positive sequence is strictly increasing. Moreover, the bounds $n^2\le a_n\le n^2+n$ have relative width $1/n\to0$ but admit $n+1$ candidate integers at each index.
\end{proposition}
\begin{proof}
For $\eta_n\in\{0,1\}$, $a_n/n^2=1+\eta_n/n^2\to1$, and
\[
\frac{a_{n+1}}{a_n}=\frac{a_{n+1}}{(n+1)^2}\frac{(n+1)^2}{n^2}\frac{n^2}{a_n}\longrightarrow1.
\]
Also $a_{n+1}-a_n=2n+1+\eta_{n+1}-\eta_n\ge2n>0$ for $n\ge1$. Choosing any finite subset of the $\eta_n$ independently is therefore consistent with both asymptotic conditions and monotonicity. The final assertion follows directly by counting integers in the interval. The wider bounds also imply both asymptotic conditions by the same ratio argument.
\end{proof}
This is a logical illustration, not a claim that actual Ramsey numbers are arbitrary sequences. Their defining graph properties impose additional restrictions. The illustration shows why a theorem about relative accuracy cannot alone be interpreted as an exact-value algorithm. Indeed, $a_n=n^2$ already satisfies the ratio limit with successive absolute differences $2n+1$ diverging to infinity.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small, x=1.16cm,y=.64cm]
\draw[->] (0,0)--(4.65,0) node[right] {$\log_{10}n$};
\draw[->] (0,-.2)--(0,4.8) node[above] {$\log_{10}(n+1)$};
\foreach \i in {1,2,3,4}{\draw[gray!25] (\i,0)--(\i,4.15);\node[below,font=\footnotesize] at (\i,0){\i};\draw[gray!25] (0,\i)--(4.05,\i);\node[left,font=\footnotesize] at (0,\i){\i};}
\draw[forest,very thick] plot coordinates {(1,1.041393)(2,2.004321)(3,3.000434)(4,4.000043)};
\foreach \x/\y in {1/1.041393,2/2.004321,3/3.000434,4/4.000043}{\fill[forest] (\x,\y) circle(2pt);}
\begin{scope}[shift={(5.8,0)}]
\draw[->] (0,0)--(4.5,0) node[right] {$\log_{10}n$};
\draw[->] (0,0)--(0,4.8) node[above] {$-\log_{10}\rho$};
\foreach \i in {1,2,3,4}{\draw[gray!25] (\i,0)--(\i,4.15);\draw[gray!25] (0,\i)--(4.05,\i);\node[below,font=\footnotesize] at (\i,0){\i};\node[left,font=\footnotesize] at (0,\i){\i};}
\draw[ochre,very thick] (1,1)--(4,4);
\foreach \i in {1,2,3,4}{\fill[ochre] (\i,\i) circle(2pt);}
\end{scope}
\node[forest,font=\footnotesize,align=center] at (2.1,-1.0) {Candidate count increases};
\node[ochre,font=\footnotesize,align=center] at (7.9,-1.0) {Relative error decreases};
\end{tikzpicture}
\caption{For $n^2\le a_n\le n^2+n$, absolute integer ambiguity grows even as relative precision improves. The right panel plots the negative logarithm of the relative width, so its increase means a decreasing width.}\label{fig:precision}
\end{figure}

\subsection{The last integer and the cost of a certificate}
For an integer $r\in\{L,L+1\}$, one additional Boolean answer determines its value. This does not imply that obtaining a certified answer is inexpensive. For example, given the reported bounds $40\le R(3,10)\le41$ \cite{ang310}, the remaining question is the existence of a triangle-free graph on 40 vertices with no independent set of size ten. One valid graph proves $R(3,10)=41$; a complete proof of nonexistence proves $R(3,10)=40$. The numerical uncertainty is one bit in the sense above, while the raw labelled graph space has $2^{780}$ elements. Neither the number of candidates for the answer nor the number of raw graph configurations determines the minimum proof cost.

The black-box model in Proposition~\ref{prop:oracle} gives a rigorous analogue: even the two-valued unknown $a=L+\mathbf 1\{\exists x:P(x)=1\}$ may require $N$ queries for an exact answer, though the interval $[L,L+1]$ requires none. The ratio of these costs is not used (the coarse output costs zero queries). The contrast is about acceptance criteria under a restricted query model, not an assertion that the real Ramsey predicate is a black box.

The exact-value task has a particularly useful certificate decomposition. Write $E_n$ for existence of a graph on $n$ vertices avoiding both forbidden cliques. By deleting a vertex from a witness, $E_{n+1}\Rightarrow E_n$; by restriction, $\neg E_n\Rightarrow\neg E_{n+1}$. Thus, for $r\ge2$,
\[
 R(s,t)=r\quad\Longleftrightarrow\quad E_{r-1}\wedge\neg E_r.
\]
The two certificates can share mathematical lemmas and computational infrastructure; their costs need not add without accounting for this sharing. A certified interval with two adjacent candidate integers already supplies the outer obligations, leaving one threshold decision. For $K$ possible integer values a binary-search procedure using an ideal exact monotone decision oracle needs at most $\lceil\log_2 K\rceil$ oracle calls, but this is not a bound on the cost of implementing any of those calls. Proposition~\ref{prop:transfer} gives the corresponding comparison for certified outputs rather than ideal answers. Neither argument imposes a difficulty ordering on incomparable objectives such as an asymptotic theorem and one exact value.

The practical implication is that every benchmark of AI mathematics should specify the precision and scope of its objective. A limit theorem, a new bound, a witness and an exact resolution should not be counted as interchangeable successes. The same distinction applies to asymptotic packing density versus a fixed-dimensional optimum, asymptotic coding bounds versus the optimal finite code, and asymptotic extremal graph counts versus exact extremal classification.

\section{Theoretical compression: definition and limits}
\subsection{A relative, auditable measure}
The phrase \emph{theoretical compression} will refer to the effect of a mathematical reduction on the amount of work necessary under an explicit baseline, rather than to a universal invariant of the problem.

\begin{definition}[Relative compression]
For two methods $m_0,m_1$ that solve the same task $T$ under the same acceptance criterion and comparable accounting conventions, let $W_0,W_1>0$ denote measured work in the same unit. The relative gain and its decimal logarithm are
\begin{equation}\label{eq:compression}
\Gamma(T;m_0,m_1)=\frac{W_0}{W_1},\qquad I_C(T;m_0,m_1)=\log_{10}\Gamma(T;m_0,m_1).
\end{equation}
A theoretical gain is attributed to a sound mathematical change of representation or reduction only to the extent supported by the comparison; execution-only optimization and resource increases are distinguished where possible.
\end{definition}

The ratio is elementary. Its value is the reporting discipline, not a new mathematical invariant. Distinct ratios should be reported for configuration counts, proof or certificate size, execution work, and end-to-end discovery-and-verification work. A count of candidates is not CPU time; source lines are not proof length in a fixed formal system; and a shorter proof need not be easier to discover or understand. In the absence of matched measurements, such comparisons are descriptive only.

The cost of finding a reduction cannot always be neglected. If a reusable reduction costs $D$ units to develop and an original method costs $A$ per instance while the reduced method costs $B<A$ per instance (including the agreed verification cost), the new route is less expensive over $q$ instances precisely when
\begin{equation}\label{eq:amort}
D+qB<qA\quad\Longleftrightarrow\quad q>\frac{D}{A-B}.
\end{equation}
This simple amortization identity highlights a reason general mathematical theories can be valuable even when their initial discovery is expensive. Real instances are heterogeneous; one should replace $q(A-B)$ by $\sum_i(A_i-B_i)$ when necessary, and state which infrastructure costs are shared.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex, node distance=5mm]
\node[draw=forest,rounded corners,fill=papergray,minimum height=11mm,text width=28mm,align=center] (a) {Original task\\$\Omega$};
\node[draw=mutedblue,rounded corners,fill=mutedblue!7,minimum height=11mm,text width=32mm,align=center,right=of a] (b) {Certified reduction\\invariant / partition};
\node[draw=ochre,rounded corners,fill=ochre!7,minimum height=11mm,text width=28mm,align=center,right=of b] (c) {Residual tasks\\$T_1,\dots,T_r$};
\node[draw=forest,rounded corners,fill=papergray,minimum height=11mm,text width=27mm,align=center,right=of c] (d) {Verified\\conclusion};
\draw[->,thick,forest] (a)--(b);\draw[->,thick,forest] (b)--(c);\draw[->,thick,forest] (c)--(d);
\draw[<->,dashed,mutedblue] ($(b.south)+(0,-3mm)$) -- node[below,font=\footnotesize]{discovery and verification feedback} ($(d.south)+(0,-3mm)$);
\end{tikzpicture}
\caption{A sound reduction can replace a large direct search with smaller residual tasks. Reduction development and verification must be accounted for; the diagram asserts no bound on the number or difficulty of residual tasks.}\label{fig:reduction}
\end{figure}

\subsection{Certified reductions and separate cost accounts}
A reduction of an existence task replaces $\exists x\in\Omega:P(x)$ by a finite disjunction of residual tasks $Q_i$. Its logical obligation is
\[
\exists x\in\Omega:P(x)\quad\Longleftrightarrow\quad \bigvee_{i=1}^r Q_i.
\]
For exclusion alone, the forward implication is sufficient: if all $Q_i$ are false then the original task is false. For construction, a reverse implication with a reconstructible witness is needed. A soundness check on residual answers is not a proof of coverage. Symmetry pruning must justify representatives; local forbidden configurations must exclude only impossible extensions. The reduction may also replace an exponentially large candidate space with a single inequality without providing explicit representatives. Its efficacy is assessed by residual work, not by how small a printed description appears.

A resource comparison should maintain separate ledgers: $C_{\rm term}$ (terminal candidates tested), $C_{\rm ext}$ (extension trials or other specified primitive operations), $W_{\rm run}$ (execution in a common unit), $W_{\rm discover}$ (including failed searches and theory development), and $W_{\rm check}$ (independent verification). Each quantity has a separate ratio when both denominators are positive. In particular, candidate counts at different stages cannot be added indiscriminately. A method with no residual enumeration has no finite candidate-count ratio relative to a nonempty raw search; record zero enumeration explicitly and report work through other measures. For comparable total work, development plus execution plus checking is the relevant sum; if resources are measured on different hardware, do not interpret CPU-year ratios as machine-independent complexity ratios. Training cost and shared libraries can be included or excluded by convention, but the choice must be recorded for all compared methods.

A further distinction is between $\Gamma$ for a fixed proof already known, and $\Gamma$ for discovery under a budget. A search algorithm may have expensive failures before reaching a good proof. Reporting only successful runs biases any comparison. For a fixed budget $B$, report $p_B=\Pr(\text{accepted result by }B)$ over a specified task/run distribution. This is distinct from work conditional on success. If failed runs are censored at the budget, neither their unknown eventual cost nor a zero cost is imputed. For reuse, state the horizon and shared cost rather than assuming that all future applications are free.

\subsection{A finite exclusion model}
Consider a finite space $\Omega$ of $N$ candidates, with a counterexample predicate $P:\Omega\to\{0,1\}$. A certificate of nonexistence can consist of sets $S_1,\ldots,S_r$ with $\Omega=\bigcup_i S_i$, together with justified assertions $P(x)=0$ for all $x\in S_i$. It is not necessary that the sets be disjoint. If every accepted certificate step eliminates at most $b$ candidates, then at least $\lceil N/b\rceil$ such steps are required, by the elementary union bound on cardinalities. This conditional statement illustrates the value of stronger exclusion rules; it is not a general lower bound on certificate size. One theorem may exclude all $N$ candidates at once, and verifying a coverage assertion may itself be difficult.

A sharper distinction between an unstructured search limit and a structured mathematical proof appears in the following standard oracle argument.

\begin{proposition}[Black-box limitation]\label{prop:oracle}
Suppose an algorithm may access $P$ only through individual candidate queries, and is promised that $P$ has either no positive value or exactly one. Every always-correct deterministic algorithm distinguishing the two cases needs $N$ queries in the worst case. Every randomized algorithm that makes at most $q$ queries on each run and errs with probability at most $\varepsilon<1/2$ on every promised input satisfies
\[
q\ge (1-2\varepsilon)N.
\]
\end{proposition}
\begin{proof}
For the deterministic case, a transcript of fewer than $N$ zero answers is consistent both with the all-zero predicate and with a positive value at an unqueried candidate. For the randomized case, run the algorithm on the all-zero input. For each candidate $x$, couple this run with the run on the predicate that is positive only at $x$, using identical randomness. The two transcripts and outputs coincide unless the all-zero run queries $x$. The probability of a positive output on the singleton input is thus at most $\varepsilon+\Pr(x\text{ is queried on the all-zero run})$. It is at least $1-\varepsilon$ by the error guarantee. Summing over $x$, the expected number of distinct queries on the all-zero run is at least $(1-2\varepsilon)N$, and it is at most $q$.
\end{proof}

\begin{remark}
The oracle restriction is essential. A Ramsey predicate is an explicit structured function of a graph, not an arbitrary unknown oracle. Its structure allows deductions that the oracle model forbids. Proposition~\ref{prop:oracle} therefore justifies only the resource barrier of unstructured search, not an inherent exponential lower bound for Ramsey numbers. Similarly, Grover's quantum query speedup \cite{grover} changes unstructured search from linear to square-root query complexity, but does not turn an exponential search space into a polynomial one in its original size parameter.
\end{remark}

Proof complexity supplies a different kind of rigorous limitation. Cook and Reckhow compared propositional proof systems in terms of shortest proofs \cite{cook}. Pudl\'ak established exponential lower bounds for unrestricted resolution proofs of particular encodings of finite Ramsey statements \cite{pudlak}. Such lower bounds do not automatically transfer to stronger proof systems or to arbitrary mathematical arguments. They demonstrate why claims about unavoidable computation must specify the representation and rules of inference.

\section{Ramsey numbers as a resource-sensitive case study}
\subsection{Raw configuration growth and elementary compression}
The classical Ramsey number $R(s,t)$ is the least $n$ such that every graph on $n$ vertices contains a clique of order $s$ or an independent set of order $t$. Equivalently, every red-blue colouring of the edges of $K_n$ contains a red $K_s$ or a blue $K_t$. Before imposing constraints or identifying isomorphic graphs, the number of labelled colourings is
\begin{equation}\label{eq:growth}
C(n)=2^{\binom n2},\qquad \frac{C(n+k)}{C(n)}=2^{kn+\binom k2}.
\end{equation}
Thus a move from $40$ to $41$ vertices multiplies the raw space by $2^{40}$, about $1.10\times10^{12}$; a move from $40$ to $45$ multiplies it by $2^{210}$, about $1.65\times10^{63}$. These are exact counts and ratios for the raw model, not forecasts of actual solver workloads. Figure~\ref{fig:growth} uses a logarithmic vertical axis so that the displayed curve is quadratic, as required by (\ref{eq:growth}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.17cm,y=.0145cm,font=\small]
\draw[->] (0,0)--(51,0) node[right] {$n$};
\draw[->] (0,0)--(0,410) node[above] {$\log_{10} C(n)$};
\foreach \x in {10,20,30,40,50}{\draw[gray!35] (\x,0)--(\x,375);\draw (\x,0)--(\x,-4) node[below]{\x};}
\foreach \y in {100,200,300}{\draw[gray!35] (0,\y)--(50,\y);\draw (0,\y)--(-.6,\y) node[left]{\y};}
\draw[forest,very thick,domain=0:50,samples=80] plot (\x,{.3010299957*\x*(\x-1)/2});
\foreach \x in {28,40,45}{\fill[ochre] (\x,{.3010299957*\x*(\x-1)/2}) circle[radius=2pt];\node[above left,text=ochre,font=\footnotesize] at (\x,{.3010299957*\x*(\x-1)/2}) {\x};}
\end{tikzpicture}
\caption{Raw labelled two-colour graph configurations. No pruning, symmetry reduction or solver complexity is represented.}\label{fig:growth}
\end{figure}

The classical root-neighbourhood argument makes the difference between counting candidates and reasoning about them explicit. For $s,t\ge 3$, set $a=R(s-1,t)$ and $b=R(s,t-1)$. In a graph on $a+b$ vertices, a chosen vertex has at least $a$ red neighbours or at least $b$ blue neighbours. In the first case the red neighbourhood contains a red $K_{s-1}$ or blue $K_t$; in the second the blue neighbourhood contains a red $K_s$ or blue $K_{t-1}$. Adjoining the root where appropriate proves the familiar recurrence
\[
R(s,t)\le R(s-1,t)+R(s,t-1).
\]
This one argument covers all labelled graphs of the required order without enumerating their colourings. It does not usually establish the exact value, but illustrates a certified reduction that works across a family. The known proof of $R(3,3)=6$ combines this recurrence with the five-cycle witness (whose complement is also a five-cycle).

\subsection{Exact values and verification methods}
Table~\ref{tab:ramsey} summarizes the nontrivial exact classical two-colour values and selected open intervals reported in the dated survey literature \cite{radz,ang310,ang55}. The proof-method column describes a known route for the upper bound, rather than every historical or contemporary proof. The evidence column distinguishes proof discovery, formalization and construction rediscovery. As of the cited DS1 revision, no new exact nontrivial two-colour clique Ramsey number had been added since the 1995 result $R(4,5)=25$.

\begin{table}[!htbp]
\centering\footnotesize
\caption{Classical two-colour clique Ramsey numbers: dated values and proof methods. F = formalization; P = partial formalization; W = rediscovery of known lower-bound witnesses using AI. W is not a new exact-value proof.}\label{tab:ramsey}
\begin{tabularx}{\linewidth}{@{}lllYY@{}}
\toprule
$R(s,t)$ & Value / interval & Upper bound & Proof / verification evidence & AI evidence \\
\midrule
$R(3,3)$ & 6 & Theoretical & Elementary; Lean \cite{kej} & F, W \\
$R(3,4)$ & 9 & Theoretical & Elementary; Lean \cite{kej} & F, W \\
$R(3,5)$ & 14 & Theoretical & Classical; Lean \cite{kej} & F, W \\
$R(3,6)$ & 18 & Theoretical & Cariolaro (2007); improved variant (2026) \cite{cari,kej} & F, W \\
$R(3,7)$ & 23 & Theoretical & Graver--Yackel; Lean with two external hypotheses \cite{kej} & P, W \\
$R(3,8)$ & 28 & Computational & SAT+CAS certificates (2025) \cite{li} & W; no new upper-bound AI claim \\
$R(3,9)$ & 36 & Computational & SAT+CAS certificates (2025) \cite{li} & W; no new upper-bound AI claim \\
$R(4,4)$ & 18 & Theoretical & Classical; Lean \cite{kej} & F, W \\
$R(4,5)$ & 25 & Computational & HOL4/SAT formal proof (2024) \cite{gauth} & W; no new upper-bound AI claim \\
\midrule
$R(3,10)$ & $40$--$41$ & Computational & Angeltveit (2025) \cite{ang310} & No upper-bound claim located \\
$R(3,11)$ & $47$--$50$ & Computational & Goedgebeur--Radziszowski \cite{goedge} & No upper-bound claim located \\
$R(5,5)$ & $43$--$46$ & Computational & Angeltveit--McKay (2026) \cite{ang55} & No upper-bound claim located \\
\bottomrule
\end{tabularx}
\par\vspace{3pt}\raggedright\footnotesize The W entries refer to AlphaEvolve's reported recovery of the known exact-number lower bounds \cite{alpha}. The AI formalization evidence refers to the 2026 Lean project and its reported AI assistance, not to original historical discoveries. Traditional SAT/CAS and proof assistants are not themselves generative AI. Kejriwal's work is a 2026 preprint; the conditional $R(3,7)$ formalization must not be read as an unconditional machine proof.
\end{table}

\subsection{Actual resources and the limits of a counting comparison}
The proof of $R(5,5)\le46$ uses linear programming and extensive computer case checking; both authors independently implemented the computational components \cite{ang55}. Even after mathematical reductions, the remaining task was substantial. The publication also illustrates the nonmonotonicity of constrained graph counts: the number of nonisomorphic graphs avoiding a clique of size four and an independent set of size five can be much larger at intermediate orders than near the extremal order. Counts of such constrained classes should not be substituted for raw labelled counts in (\ref{eq:growth}).

A particularly instructive counterexample to a naive growth argument is the 2025 proof of $R(3,10)\le41$ \cite{ang310}. Its author compares the earlier $\le42$ project with the new computation. The approximate number of $(3,8)$ graphs considered increased from $80$ million to $150$ billion, while total reported CPU time fell from about $50$ years to about $3$ years. Table~\ref{tab:actual} presents the arithmetic comparison. It is not a controlled benchmark: the target, implementations, machines and workload composition differ. In particular, dividing aggregate CPU time by the count of one graph class would not give a comparable per-graph runtime measurement. The comparison does establish that graph counts alone do not determine practical work. Section 5 of \cite{ang310} provides a concrete mechanism: for a degree-seven regular target, compatibility of partial neighbourhood gluings can be checked through degree sequences, indexed by a hash map, rather than comparing all pairs of extensions. This combines a mathematical necessary condition with an implementation change. The nominal $150$ billion figure describes a constrained graph class; it is not a count of identical primitive operations executed by both projects.

\begin{table}[!htbp]
\centering\small
\caption{Reported resource comparison in Angeltveit \cite{ang310}. Ratios are calculated from approximate published values; they do not isolate a causal speedup.}\label{tab:actual}
\begin{tabularx}{\linewidth}{@{}Yrrr@{}}
\toprule
Measure & Earlier bound $42$ & Later bound $41$ & Later / earlier \\
\midrule
$(3,8)$ graphs considered & $8.0\times10^7$ & $1.5\times10^{11}$ & $1875$ \\
Cumulative CPU years & $50$ & $3$ & $0.06$ \\
\bottomrule
\end{tabularx}
\end{table}

Theory can also alter the asymptotic question itself. Campos, Griffiths, Morris and Sahasrabudhe established $R(k,k)\le(4-\epsilon)^k$ for an absolute $\epsilon>0$ \cite{campos}, improving the classical exponential base. This concerns a whole family of numbers rather than an individual exact value. It illustrates why finite-instance difficulty and asymptotic-theory difficulty must be distinguished.

\subsection{A reproducible small-scale compression illustration}\label{sec:pilot}
To make the accounting distinction concrete, we implemented two deterministic procedures for the same complete counting task: the number of labelled triangle-free graphs and, among them, the number avoiding an independent set of size three or four. We count labelled graphs, not isomorphism classes, and use identical vertex sets $[n]$ for $3\le n\le7$. This small example is a validation of the reduction and accounting method, not a benchmark of AI versus humans and not a new Ramsey result.

The direct procedure enumerates every bit mask on the $\binom n2$ possible edges and tests each triangle. The recursive procedure starts at the one-vertex graph. To extend a triangle-free graph $H$ on $n-1$ vertices, choose the neighbours $S$ of the new vertex. The resulting graph is triangle-free if and only if $S$ is independent in $H$. This follows because any newly formed triangle must contain the new vertex and two adjacent vertices of $S$. Conversely every triangle-free graph on $[n]$ has a unique restriction to $[n-1]$ and unique last-vertex neighbourhood, so no labelled graph is omitted or generated twice. If $I(H)$ is the number of independent subsets of $H$, including the empty set, then
\begin{equation}\label{eq:tf}
T_n=\sum_{H\in\mathcal T_{n-1}} I(H),\qquad |\mathcal T_{n-1}|=T_{n-1}.
\end{equation}
After generation, an independent-set test determines whether the complement avoids a blue triangle or a blue four-clique. The supplied Python script compares the complete sets of generated bit masks, checks absence of duplicates, and uses two separate implementations of the blue-clique test. Both sets and both witness counts agree at every reported order.

\begin{table}[!htbp]
\centering\small
\caption{Executed small labelled-graph census. $C_n=2^{\binom n2}$; $A_n=T_{n-1}2^{n-1}$ counts last-step neighbourhood trials in the recursive route, not total execution work. $W_{3,t}$ counts graphs avoiding a red triangle and blue $K_t$.}\label{tab:pilot}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $C_n$ & $T_n$ & $A_n$ & $W_{3,3}$ & $W_{3,4}$ & $C_n/T_n$ \\
\midrule
3 & 8 & 7 & 8 & 6 & 7 & 1.14 \\
4 & 64 & 41 & 56 & 18 & 40 & 1.56 \\
5 & 1024 & 388 & 656 & 12 & 322 & 2.64 \\
6 & 32768 & 5789 & 12416 & 0 & 2812 & 5.66 \\
7 & 2097152 & 133501 & 370496 & 0 & 13842 & 15.71 \\
\bottomrule
\end{tabular}
\end{table}

At order seven, the raw-to-terminal count gain is about $15.71$, whereas the ratio of raw masks to final extension trials is only about $5.66$. If all extension stages from two through seven are charged once, the recursive procedure makes $383634$ neighbourhood trials (excluding output verification); these are not the same operations as raw full-graph tests. In particular, there is no justified statement that the procedure is $15.71$ times faster. For $R(3,3)$, the classical recurrence and five-cycle witness prove the same exact value without this census at all. The comparison illustrates three distinct levels: raw enumeration, sound structural restriction with residual search, and a direct theorem.

The supplement \texttt{verify\_small\_ramsey.py} reproduces Table~\ref{tab:pilot} without external dependencies and emits a CSV. This is a matched comparison of counting outputs, not a matched comparison of discovery budgets. Larger graph sizes and modern isomorphism algorithms are intentionally outside this demonstration. The experiment cannot be extrapolated to $R(5,5)$ or $R(6,6)$ without new evidence.

\subsection{Why fewer candidates need not imply cheaper discovery}\label{sec:sampling}
A useful bridge between the census and the resource ledger is the following simple identity. Let $\Omega$ have $N$ elements, let $S\subseteq\Omega$ be an admissible restricted class of $M>0$ elements, and suppose all $w>0$ valid witnesses lie in $S$. Independent uniform sampling with replacement from $\Omega$ succeeds on each draw with probability $w/N$; an ideal independent uniform sampler on $S$ succeeds with probability $w/M$. The expected numbers of draws to the first witness are $N/w$ and $M/w$. These are draw counts, not automatically computational costs.

\begin{proposition}[Rejection sampling can cancel a count gain]\label{prop:reject}
If uniform draws from $S$ are obtained exclusively by drawing uniformly from $\Omega$ and rejecting all draws outside $S$, the expected number of original draws required to reach the first witness is still $N/w$. The ratio $N/M$ in expected accepted draws is exactly offset by the mean number $N/M$ of original draws per accepted draw.
\end{proposition}
\begin{proof}
Each accepted draw is uniform on $S$, because every element of $S$ has equal original sampling probability. The number of original draws until a witness is geometric with parameter $w/N$: rejection of elements outside $S$ does not alter whether an original draw is a witness. Its expectation is $N/w$. Equivalently, the waiting time for each accepted draw has expectation $N/M$ and is independent of the identity of that accepted draw; multiplying by the expected number $M/w$ of accepted draws gives the same identity.
\end{proof}

A direct generator of the constrained space may deliver a real advantage if its development, generation, storage and testing costs are low enough. In a simplified independent-draw accounting with mean costs $a$ and $b$ per draw (including testing) in the two spaces, and one-time development cost $D$, the expected costs of the respective successful searches are $aN/w$ and $D+bM/w$. The formula assumes finite mean costs and identically distributed independent trials, with the mean cost of a fresh trial defined before its success is known. One can derive it by summing the expected trial cost conditional on reaching that trial; the cost of a trial may depend on its own outcome. The restricted route has lower expected cost precisely when
\[
 Dw+bM<aN.
\]
The restricted route can lose even when $M\ll N$. Conversely, an explicit constructive proof need not resemble a sampler at all. For $w=0$, repeated random failure cannot certify exclusion without additional mathematical information. A valid positive lower bound on $w/N$ conditional on existence can turn a finite failed search into a statistical statement with a stated error probability, but not into an unconditional exclusion certificate.

The census in Table~\ref{tab:pilot} gives exact probabilities for the illustrative uniform-draw models. Table~\ref{tab:draws} reports the expected draw counts and the smallest number $q_{.95}$ of independent draws with at least $95\%$ probability of finding a witness, where $q_{.95}=\lceil\log(0.05)/\log(1-p)\rceil$ for $0<p<1$. The ideal restricted sampler is a hypothetical uniform draw from the already enumerated triangle-free class; any cost of preparing that class or sampling from it must be charged separately. The table is calculated from verified counts, not from stochastic timing experiments or AI trials.

\begin{table}[!htbp]
\centering\small
\caption{Exact draw-model quantities calculated from the census. The dash indicates that no witness can be drawn. A 95\% search success probability is not a proof of nonexistence after failure.}\label{tab:draws}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Task & $w$ & $N/w$ & $M/w$ & $q_{.95}$ raw & $q_{.95}$ restricted \\
\midrule
$(3,3);\ n=5$ & 12 & 85.33 & 32.33 & 255 & 96 \\
$(3,3);\ n=6$ & 0 & -- & -- & -- & -- \\
$(3,4);\ n=6$ & 2812 & 11.65 & 2.06 & 34 & 5 \\
$(3,4);\ n=7$ & 13842 & 151.51 & 9.64 & 453 & 28 \\
\bottomrule
\end{tabular}
\end{table}

This example gives the notion of structural leverage a concrete test: a useful reduction must provide an effective way to exploit the restricted representation, not just establish that many original possibilities are irrelevant. It also explains why validated construction progress and full exclusion cannot be equated by counting sampled configurations. No real-world solver speed or claim about asymptotic Ramsey complexity follows from the sampling model.

\section{AI-assisted results: construction, exclusion and theory}
The program-search system FunSearch improved cap-set constructions, using an evaluator to select useful programs \cite{fun}. In the same spirit, AlphaEvolve evolved code for constructing Ramsey witnesses. Its April 2026 version reports nine improvements: $R(3,13):60\to61$, $R(3,18):99\to100$, $R(4,13):138\to139$, $R(4,14):147\to148$, $R(4,15):158\to159$, $R(4,16):170\to174$, $R(4,18):205\to209$, $R(4,19):213\to219$, and $R(4,20):234\to237$ \cite{alpha}. These are historical increments in lower bounds, not necessarily the latest bounds at every subsequent date. They are not exact-value determinations.

For a given $n,s,t$, an $n$-vertex graph avoiding both cliques is a witness to $R(s,t)>n$. For fixed $s,t$ its validity can be checked by inspecting at most $\binom ns+\binom nt$ vertex subsets. By contrast, the failure of a randomized search for such a graph is not a proof of $R(s,t)\le n$. The latter requires a global mathematical deduction or an exhaustive procedure with a verified completeness argument. The asymmetry is logical; it does not assert that every existence problem is computationally easier than every universal problem.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\node[draw=forest,rounded corners,fill=papergray,minimum width=65mm,minimum height=11mm,align=center] (e) at (-3.55,0) {Existence: $\exists G$ with $P(G)=1$};
\node[draw=ochre,rounded corners,fill=ochre!8,minimum width=65mm,minimum height=11mm,align=center] (u) at (3.55,0) {Exclusion: $\forall G,\ P(G)=0$};
\foreach \x in {0,...,6}{\foreach \y in {0,...,2}{\fill[forest!35] ({-5.6+.64*\x},{-1.18-.37*\y}) circle(2.5pt);\fill[ochre!40] ({1.5+.64*\x},{-1.18-.37*\y}) circle(2.5pt);}}
\fill[forest] (-3.04,-1.55) circle(4.5pt);\draw[forest,very thick] (-3.04,-1.55) circle(7.5pt);
\draw[ochre,thick,rounded corners] (1.21,-2.15) rectangle(5.63,-.94);
\node[align=center,font=\footnotesize] at (-3.55,-2.65) {One verified witness suffices};
\node[align=center,font=\footnotesize] at (3.55,-2.65) {Every candidate must be covered\\(not necessarily enumerated)};
\end{tikzpicture}
\caption{Different acceptance criteria for a lower bound and an upper bound. A verified universal argument can cover many candidates simultaneously.}\label{fig:asymmetry}
\end{figure}

\subsection{Asymptotic breakthroughs are not exact-value determinations}
The 2026 theorem attributed to an internal OpenAI model establishes, for fixed $k\ge2$,
\[
\lim_{\ell\to\infty}\frac{R(k,\ell+1)}{R(k,\ell)}=1,
\]
and in fact bounds this ratio by $1+\ell^{-c_k}$ for some $c_k>0$ and sufficiently large $\ell$, using dependent random choice \cite{ratio}. This is a substantial theoretical result, not a counterexample to the specific thesis about residual computational barriers in exact Ramsey-number determination. It controls the relative increment
\[
\frac{R(k,\ell+1)-R(k,\ell)}{R(k,\ell)},
\]
not the absolute increment or the candidate interval for an individual number. Proposition~\ref{prop:precision} illustrates the information distinction. The result supplies evidence of AI's ability to construct uniform mathematical arguments and may inspire new exact-value tools, but does not itself determine a new exact nontrivial two-colour Ramsey value.

Similarly, the reported superexponential lower bound for multicolour triangle Ramsey numbers \cite{ten} concerns a parameter family, not a fixed two-colour exact value. These results are positive evidence of structural mathematical discovery, not adverse evidence against a claim limited to particular exact-determination methods. They would rebut the much stronger and unintended claim that AI cannot make theoretical advances in Ramsey theory. Conversely, one future exact solution would not establish that all larger exact instances admit feasible methods. Evidence must be indexed by objective, proof mechanism, and resources. Numerical bounds also cross this distinction: the computational proof of $R(5,5)\le46$ is not an exact determination, yet it requires global exclusion at a specified size. Thus it is the residual certificate obligation, rather than the word ``bound'' or ``exact'' alone, that determines the relevant resource model.

Formalization has also made important progress on known results. The 2026 Lean development of Kejriwal includes a search-free upper bound for $R(3,6)$ based on Cariolaro's argument, while its treatment of $R(3,7)$ imports two unproved-in-that-development hypotheses \cite{kej}. Li et al. produced independently checkable SAT+CAS certificates for $R(3,8)$ and $R(3,9)$ \cite{li}. The IJCAI paper reports a 59-hour sequential SAT+CAS run for its $R(3,8)$ encoding, compared with a seven-day timeout for the tested SAT-only solver; the symmetric encoding had a different runtime. Such comparisons should preserve task and implementation details. Formalizing an existing theorem is valuable, but it belongs to a different outcome category from improving a mathematical bound.

\section{Structural insight and proof understanding}
\subsection{Operationalizing structural insight}
We use \emph{structural insight} (or depth of mathematical insight) as a descriptive term for the ability to recognize and create mathematical representations that enable reasoning beyond merely following a supplied route. It is not an established scalar measure of intelligence. We propose five observable kinds of contribution (Table~\ref{tab:insight}); a successful project may contain several, and no strict ordering or one-dimensional score is assumed.

\begin{table}[!htbp]
\centering\small
\caption{An observational rubric for structural contributions.}\label{tab:insight}
\begin{tabularx}{\linewidth}{@{}p{.23\linewidth}YY@{}}
\toprule
Contribution & Observable evidence & What is insufficient \\
\midrule
Pattern recognition & A testable regularity across instances & A few selected examples \\
Strategy selection & Justified choice of route, including abandoned alternatives & Success after the solution is supplied \\
Structural transfer & A valid adaptation from another mathematical setting & Superficial analogy \\
Structural creation & A useful new invariant, compatible construction or reduction & A new name for an equivalent definition \\
Paradigm creation & A coherent mechanism that independently yields several results & One long proof or several restatements \\
\bottomrule
\end{tabularx}
\end{table}

The distinction is particularly important for human--AI systems. A model may retrieve an old argument, adapt its hypotheses, synthesize a new compatibility construction, or generate a complete novel theorem. These achievements are related but not identical. A research log should record the origin of key definitions and reductions, human-supplied prompts and lemmas, tool use and evidence of prior work. Independent subject experts should judge novelty and validity; disagreements should be recorded rather than collapsed into an unexplained score.

\subsection{A documented contribution profile}
The five manifestations in Table~\ref{tab:insight} describe contributions, not presumed internal cognitive mechanisms. We propose a record
\[
\mathcal I=(V,N,A;\,P,S,T,C,G;\,L,U),
\]
where $V$ denotes validation status, $N$ novelty relative to dated literature, $A$ attribution of the key step, the five middle coordinates describe the contribution types in the table, and $L,U$ record measured leverage and transfer evidence. Each of the five coordinates is coded separately as 0 (reviewed, no documented contribution of this type), 1 (documented candidate contribution but not independently validated), 2 (validated documented contribution), or NA (insufficient evidence). These codes are ordinal evidence grades, not magnitudes of intelligence, and must not be summed into a ``creativity score.'' An evidence grade of 2 is not synonymous with novelty. A correct rediscovery can have grade 2 while $N$ says known. Record the exact mathematical inference and the comparison source. For $N$, distinguish known, novel combination of known tools, newly justified structure, unresolved priority, and insufficient evidence. For $A$, distinguish model, human, joint, and unknown origin, with the contemporaneous log or author account cited; do not infer who discovered an idea from the final proof text.

Leverage $L$ is a vector of the measured gains from the compression framework above (separately reported for work, terminal counts and certificate size); transfer $U$ records a list of different task instances where the proposed mechanism has been proved applicable, including failures. Missing work measurements remain NA. A reusable pattern is not shown by a set of equivalent restatements. For an independent assessment, two reviewers code each critical inference with a stated baseline, record agreement per dimension, and adjudicate discrepancies transparently. To compare systems, hold available tools, prompts, time and acceptance criteria fixed as far as practical. Report the proportion of units assessed and retain NA rather than interpreting missing logs as lack of insight. This is an operational proposal, not a validated psychometric instrument.

\begin{table}[!htbp]
\centering\small
\caption{Worked evidence profiles. A public output supports an observable contribution, but does not by itself establish its novelty, origin or resource gain. No numerical insight scores are assigned retrospectively.}\label{tab:profiles}
\begin{tabularx}{\linewidth}{@{}p{.24\linewidth}YY@{}}
\toprule
Case & Supported observation & Inference not justified \\
\midrule
AlphaEvolve \cite{alpha} & Search-program generation with new finite witnesses; reuse across cells & A rate of success on all global exclusion tasks, or a general theory of exact values \\
Ramsey ratio \cite{ratio} & Uniform argument using dependent random choice; mathematical transfer & New exact values, or resource-free resolution of finite instances \\
Alp\"oge--Claude \cite{alpo,ask,rubin} & Validated theorem, reported compatibility construction and reuse of prior techniques & Every technique is novel, or proof size measures insight \\
Kejriwal \cite{kej} & Formalization and an improved argument for a known bound & New Ramsey number, or all conditional formalizations completed \\
\bottomrule
\end{tabularx}
\end{table}

The RH case makes the distinction between local novelty and global synthesis concrete. An earlier theorem may justify each local transformation, while the problem of selecting one auxiliary structure compatible with several hypotheses remains new. A literature match for an individual inference is neither a disproof of global originality nor evidence that the model discovered the earlier result independently. Askianakis's documented comparison \cite{ask} is thus complementary to an attribution log. The proposed profile also differs from the structural-hypergraph perspective of Barkeshli, Douglas and Freedman \cite{bark}, which concerns the organization of mathematics as a whole: our unit is a dated task and its certified contribution under a resource convention. Liu's proposed falsifiable theses \cite{liu} motivate similarly explicit tests, whereas here the emphasis is on objective granularity, resource accounting and comparison with baseline methods.

\subsection{What the Riemann hypothesis case does and does not show}
The RH case shows that AI-assisted proof development can operate on a remarkable scale. Rubinstein reports an original Lean library of approximately $17$ million source lines and $175{,}187$ modules, independent kernel checks, and much shorter versions released on 25 November 2026 by Luke Sernau and collaborators \cite{rubin}. The public expository guides distinguish deductions written out for human readers from important estimates whose proofs remain in the formal library. Source compression is not an instance of (\ref{eq:compression}) for total mathematical effort: dependencies, line-count conventions, proof search, refactoring and validation can have very different costs.

Alp\"oge's announcement and remarks, as described in the contemporary records, report substantial AI involvement in mathematical construction \cite{alpo,rubin,rhledger}. However, attributing every conceptual step in the final proof to unprecedented AI invention would be premature. Askianakis \cite{ask} examined 58 steps and reported that all used previously documented techniques, with 48 having a comparable earlier argument for the complete inference. The study also identified an unresolved issue for reconstructing an end-to-end proof solely from prior work. This is evidence for the importance of recombination and compatibility, not a proof that the final theorem contains no novel insight. Moreover, the reconstruction is a selective preprint and not an exhaustive audit of all dependencies.

The distinction between proof acceptance and understanding is longstanding. Thurston emphasized mathematical progress beyond formal statements and deductions \cite{thurston}. The Clay Mathematics Institute's 4 December 2026 statement similarly emphasizes rigorous human understanding and the established prize-evaluation process \cite{cmi}. A correct machine-checked proof, an explanatory mathematical account, and prize recognition are distinct milestones. Hassanat's December 2026 Proof Atlas \cite{atlas} proposes a distributed human audit organized by dependency units; its build and axiom checks have been reported, but its structured human audit was still pending in the cited version. This offers a concrete example of review progress that can be measured separately from kernel acceptance. The 2016 Boolean Pythagorean triples proof provides an earlier instance: an approximately 200-TB DRAT proof and a compressed 68-GB reconstruction certificate \cite{heule} demonstrate that large-scale validation and concise mathematical explanation need not coincide.

\subsection{Relationship to prior work}\label{sec:related}
The present framework is intended to complement, not replace, existing theories of proof complexity, algorithmic search and mathematical discovery. Table~\ref{tab:related} makes the contrast at the level of research questions. In particular, the elementary definitions and propositions in Sections~\ref{sec:unified}--\ref{sec:sampling} are not claims to a new complexity class, new information-theoretic lower bound or novel Ramsey theorem. Their function is to make an interdisciplinary comparison reproducible and to prevent incompatible outcome and cost measures from being conflated.

\begin{table}[!htbp]
\centering\small
\caption{Selected related work and the different question addressed here. This is a purposive literature comparison, not an exhaustive novelty survey.}\label{tab:related}
\begin{tabularx}{\linewidth}{@{}p{.23\linewidth}YY@{}}
\toprule
Source & Main question or contribution & Task-centred distinction in this article \\
\midrule
Cook--Reckhow; Pudl\'ak \cite{cook,pudlak} & Relative proof-system strength; proof-length lower bounds for specified encodings & Track changes of proof model, acceptance and charged discovery resources separately \\
Thurston \cite{thurston} & Mathematical progress beyond formal proof & Record validation, explanation and transfer as separate milestones \\
Barkeshli et al. \cite{bark} & Global mathematical structure and automated discovery & Make the unit of assessment a dated task with explicit acceptance and budget \\
Liu \cite{liu} & Falsifiable theses concerning machine reasoning & Specify objective-conditioned, operational comparison protocols and forecast rules \\
Askianakis \cite{ask} & Prior-technique reuse and compatibility in one AI-assisted proof & Separate validity, prior-art comparison, source attribution and measured leverage \\
FunSearch; AlphaEvolve; formal proof search \cite{fun,alpha,tsou} & Demonstrated program or proof discovery methods & Compare target types and verification obligations without pooling heterogeneous success counts \\
\bottomrule
\end{tabularx}
\end{table}

A distinctive implication of the synthesis is that no single measurement is sufficient: a small answer interval is not evidence of a cheap certificate, a large raw graph space is not a lower bound for structured proof, and a short or long formalization is not a measure of mathematical novelty. The proposed comparison is therefore deliberately indexed by task and context. For a finite-instance study, the observable consequences are improved certified outcomes at the same budget or reduced charged resources at the same outcome; for a broader theory, there is the additional opportunity to test transfer to new task instances. This is a methodological contribution, not a priority claim about the individual ideas of amortization, proof checking, or structural abstraction.

\section{Three representative problem families}
The following contrast is intended as a research-mechanism comparison, not as a ranking of the conjectures or a standard taxonomy of mathematics (Table~\ref{tab:families}).

\begin{table}[!htbp]
\centering\small
\caption{Distinct obstacles in finite, iterative and arithmetic problems.}\label{tab:families}
\begin{tabularx}{\linewidth}{@{}p{.18\linewidth}YYY@{}}
\toprule
 & Ramsey theory & Polynomial chains / iteration & Higher-degree Diophantine equations \\
\midrule
Representative & $R(5,5), R(6,6)$ & Collatz conjecture & Generalized Fermat (Beal form) \\
Object & Finite coloured graphs & Iteration on positive integers & Integer solutions with variable exponents \\
Goal & Exact value or improved bound & Global convergence to $1$ & Exclude collectively coprime positive solutions \\
Main obstacle & Combinatorial explosion and global exclusion & Control all trajectories & Uniform arithmetic constraints across exponent families \\
Role of theory & Reduce or eliminate search & Global descent, induction, dynamical structure & Algebraic and arithmetic structure \\
\bottomrule
\end{tabularx}
\end{table}

For Ramsey numbers, individual decision problems at a fixed size are finite and decidable by explicit enumeration in principle, although this need not be feasible. For Collatz, define $F(n)=n/2$ for even $n$ and $F(n)=3n+1$ for odd $n$. The conjecture concerns every positive integer, not a finite range of starting points. Even powerful almost-everywhere results, such as Tao's logarithmic-density theorem \cite{tao}, do not establish the universal assertion. The term polynomial chains here refers descriptively to repeated piecewise polynomial rules, not a standard disciplinary label.

In the Beal form of the generalized Fermat conjecture, $x^p+y^q=z^r$ with positive integers $x,y,z$ and $p,q,r\ge3$ should imply $\gcd(x,y,z)>1$. This is the Beal conjecture \cite{beal}. Fermat's last theorem covers the equal-exponent case. There is extensive literature on particular exponent families and more general equations \cite{ferm}. Solving many fixed exponent cases does not by itself establish a single argument for all cases. The distinction between complete finite classification, almost-everywhere control, and uniform infinite statements is fundamental to assessing the evidence furnished by search.

\section{Prospective evaluation and dated forecasts}\label{sec:eval}
\subsection{Testable research hypotheses}
The case studies are suggestive, not a statistically representative sample. We propose the following empirical hypotheses for a prospective campaign:
\begin{enumerate}
\item \textbf{H1 (feedback asymmetry).} Under matched resource budgets, explicit witness-construction tasks with informative evaluators show a higher rate of independently validated improvements than matched global-exclusion tasks. A replicated comparison yielding no such advantage, or a reversed advantage, would count against the hypothesis in the studied population.
\item \textbf{H2 (structural leverage).} For a pre-specified cohort of repeated-task families, reduction-oriented methods will yield a greater median end-to-end compression gain than execution-only optimization of the same baseline at a pre-specified reuse horizon, with development and checking costs included. A nonpositive median paired difference counts against this prediction. Cases with negligible or negative amortized gain should be reported.
\item \textbf{H3 (separation of milestones).} In a cohort of large formal AI-assisted proofs, independent correctness validation will precede a satisfactory expert explanatory reconstruction in more than half of the cases that reach both milestones within a pre-specified observation window. Record the time to each milestone and right-censored cases separately. The reconstruction criterion must be set beforehand, with blinded expert ratings where feasible. A short source file is not a proxy for understanding.
\item \textbf{H4 (precision-conditioned progress).} In a pre-specified cohort of unresolved exact numerical tasks, assign each task its strongest verified outcome by the budget deadline: no new numerical result, improved but still non-exact interval, or exact determination. The prediction is that the proportion with improved but non-exact intervals exceeds the proportion with exact determinations, with common denominator all eligible attempted tasks. This comparison uses exclusive outcome categories, not the tautological inclusive inequality of Proposition~\ref{prop:transfer}. Report baseline candidate counts (including a separate $K=2$ stratum), attempts at both threshold directions, and the first time of each improvement. An exact-resolution proportion at least as large as the non-exact-improvement proportion counts against H4 in the studied cohort. Cohort selection, budget, and stopping rules must be specified before results; the claim is not a universal law.
\end{enumerate}

A practical study would freeze a dated task set and stratify by target type, known tools and baseline difficulty. Compare human-led, AI-only, and human--AI conditions where realistic; define which tools, time, and feedback each receives. Record all attempts, including failures and timeouts, and report budget-conditioned success rates with denominators. For example, if $n_a$ eligible tasks are attempted in a stratum and $s_a$ new, independently validated results are obtained, report $s_a/n_a$ alongside resources and uncertainty intervals; avoid interpreting unmatched publication counts as a causal estimate. A task with no attempt must not be silently treated as a failed attempt. Newly discovered prior proofs are rediscoveries. Distinguish improvements in bounds from exact resolutions and asymptotic theorems. This is a proposed protocol, not a completed experiment.

The feasibility of studying open problems at scale is supported by Tsoukalas et al. \cite{tsou}, whose 2026 report describes nine autonomous solutions among 353 evaluated open Erd\H{o}s problems. That is a result for their particular task collection, agent and evaluation, not a general probability for the forecasts below. Related discussions of structural representations and machine reasoning include \cite{bark,liu}.

\subsection{A prospective comparison design}
A future resource-bounded study should sample tasks before observing results and publish a manifest with a stable identifier, statement and baseline certificate for each. Separate exact determination, one-sided bounds, asymptotic results and theorem discovery; within numerical tasks record the starting integer interval. Existence and exclusion should be stratified by the actual truth status when known to the benchmark designer, while withholding it from the tested system. If an exact problem has unknown truth status, report the two attempted directions and their budgets rather than labeling failure as nonexistence. Allocate identical hardware and time budgets where possible, log model/version and human inputs, and include all runs. On tasks chosen from known results for controlled validation, prevent known-proof retrieval from being confused with new mathematical discovery. On genuinely open tasks, an independent prior-art audit is required before declaring a new result.

For H1, use matched graph families and similar sizes and hold common tools and allocated budgets fixed, while separately recording the feedback naturally available for each objective. Use the same definition of an accepted improvement and equivalent stopping rules. Report task-level paired differences and uncertainty intervals that respect clustering; otherwise describe the comparison as observational rather than causal. H2 requires a matched task, a frozen baseline and a predeclared reuse horizon; report $D$ separately, then compare total cost with and without development for each horizon. H3 records the first independent statement-and-proof verification date and the first expert explanatory reconstruction date, not the first media announcement. An explanatory reconstruction must identify the essential objects, implications, dependencies and why a key estimate works, with no unexplained crucial gap at the declared level of detail. For H4, fix one numerical task per parameter pair, distinguish partial from complete progress, and report the original interval width and whether both acceptance criteria can be obtained from the same certificate. A verified exact result may also imply a bound improvement, but is counted once at its strongest achieved level in the primary comparison. Publish raw denominators, timeouts, excluded tasks and reasons. No hypothesis is claimed to have been statistically tested by the small census.

The data schema in the supplement records task objective, acceptance rule, previous literature, AI role, evidence grade, method, compute allocation, elapsed and cumulative work, validation date, and outcome. A task-level record can contain multiple attempts with separate run identifiers. The primary endpoint is fixed before inspecting outcomes. To make the method reproducible, register the task manifest, grouping and resource convention; store a dated immutable source identifier and the validation record for each accepted result; and publish the denominators, excluded tasks, attempted tasks with no result, timeouts and unknown measurements. For H3, use two independent subject reviewers and a predeclared explanation rubric (faithful statement, essential objects, justified critical transitions and explicit dependencies). Assess each item separately and adjudicate disagreements. Treat unavailable explanations and uncompleted checks as censored observations, not as negative proof verdicts. For H2, disclose failed reduction development and shared costs, rather than averaging only routes that already succeeded. For H4, report the exclusive counts, including the $K=2$ stratum; a task with no new result is not a partial success. Future trials should register the evaluation procedure before results and distinguish a contradicted hypothesis from an inconclusive result due to missing data.

\subsection{Original forecasts: P-001}
The six forecasts in Table~\ref{tab:pred} preserve the targets and deadline of the public essay \cite{site}. The baseline is 10 December 2026 and the observation period ends 31 December 2027. They are qualitative judgments, not calibrated probabilities. Each requires substantive AI involvement in the mathematical research; merely drafting, translating or formalizing a previously known proof does not constitute a new solution. P6 is explicitly a forecast of verification of an already announced claim, not a forecast of new discovery.

\begin{table}[!htbp]
\centering\small
\caption{Prospective registry P-001. Original qualitative judgments retained.}\label{tab:pred}
\begin{tabularx}{\linewidth}{@{}l>{\RaggedRight\arraybackslash}p{.23\linewidth}Y>{\RaggedRight\arraybackslash}p{.15\linewidth}@{}}
\toprule
ID & Objective & Acceptance criterion by 31 Dec. 2027 & Assessment \\
\midrule
P1 & Open Erd\H{o}s problems & At least 10 previously unresolved distinct problems with substantial AI involvement and independent validation. & Higher \\
P2 & Ramsey lower bounds & At least one valid new lower-bound improvement for $R(3,k)$ or $R(4,k)$ with $k\ge10$. & Higher \\
P3 & Lonely runner & A first independently verifiable proof for at least one fixed case of 18 or more runners. & Medium \\
P4 & $R(3,10)$ & Determine whether the exact value is 40 or 41, with independent validation. & Medium-low \\
P5 & Erd\H{o}s--Straus & A complete proof or counterexample to the general conjecture. & Low / exploratory \\
P6 & Announced number-theory results & Substantive independent verification of at least one of the specified 7 December claims. & Special watch \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Rationale.} P1 and P2 concern research settings with reusable tools and clearly verifiable targets. P3 follows the progression of fixed-size lonely-runner work, including a 2026 preprint on fourteen and fifteen runners \cite{runner}; the larger target was chosen in the original essay to avoid treating earlier claimed fixed cases as new forecasts. P4 deliberately contrasts witness search with universal exclusion: a valid 40-vertex witness immediately implies $R(3,10)=41$, whereas a complete exclusion establishes 40 \cite{ang310}. P5 concerns the assertion that every $n\ge2$ admits positive integers $x,y,z$ with $4/n=1/x+1/y+1/z$; extensive local results need not yield a universal theorem \cite{dahan}.

For P6, the designated claims include RH for Dedekind zeta functions beyond the Dirichlet setting, Artin holomorphy, a new independently verifiable abc proof, and effective Mordell or Vojta-type results. Contemporary reporting describes the 7 December archive as containing theorem statements without full proofs \cite{statements,claimreport}. The archive is used to identify the claims, not to certify them. None is counted as verified solely on the basis of this release. The abc item does not erase the prior publication and dispute surrounding Mochizuki's proof \cite{iut,dispute}; its target is a new independently validated proof. Later verification should identify the exact statement, hypotheses, proof and independent check.

\paragraph{Assessment protocol.} Archive the original task definitions and date. For P1, use the dated community catalogue snapshot pinned in Section~\ref{sec:registry}; count distinct original problem identifiers and check prior literature as of the baseline. Its status labels are screening data, not independent proof of openness. For P2 compare against the best established bound at the baseline, not simply the pre-AlphaEvolve bound. For P3 fix the runner-count convention (total runners, not the number remaining after fixing a reference runner) and exclude any baseline proof already publicly available and valid. For P4--P6 require the actual stated proposition, not a related conditional theorem or a weaker result. For every item record the first public date, source identifier, exact result, attribution evidence, validation status, and outcome (met, not met, or unresolved). A public announcement with no complete proof never suffices. If baseline status cannot be reliably reconstructed, flag uncertainty rather than force a positive or negative score. Qualitative assessments are retained without retroactively converting them into probabilities.

\subsection{Frozen catalogue and assessment manifest}\label{sec:registry}
We pin the community Erd\H{o}s problem database to commit \texttt{bd1414b09fc1} (full hash in the supplement), committed 9 December 2026 at 23:38:04 UTC \cite{erdosdb}. The \texttt{data/problems.yaml} blob begins \texttt{e7c5e7583076} (full hash in the supplement). A parse of its 1221 distinct entries returned 516 marked open, 9 verifiable, 27 falsifiable, 7 decidable, and 57 in the corresponding open/falsifiable/decidable categories additionally marked Lean. We retain the entire immutable catalogue as the reference population for the primary P1 forecast; 559 non-Lean unresolved-status records form a provisional screening subset, while the other 57 open-status records flagged Lean require specific baseline adjudication. Statuses not marked unresolved may also be audited if evidence indicates a misclassification. The catalogue is not a substitute for the original question and proof audit. In particular, a proof posted before the baseline but only checked later is not a new mathematical discovery under P1. Variants count only if they settle the original question as stated; duplicate IDs or subdivisions do not inflate the count. The supplement contains the commit, blob, status counts, a complete extracted 1,221-identifier status roster, and a script for independently reconstructing it from the pinned YAML. This is a frozen reference catalogue, not a claim that all 616 status-marked entries were genuinely open on 10 December.

For P2 the baseline is the best verified lower bound for the specified pair known on 10 December 2026, supported by dated DS1 revisions, later literature and available constructions; the registry records a pair-specific citation when a claim is assessed. The April 2026 AlphaEvolve gains are already baseline results and cannot be counted again. We do not claim an exhaustive table for every $k\ge10$ is frozen. P3 uses the total number of runners, with 14 and 15 treated as previously reported preprint results \cite{runner}; any valid publicly available pre-baseline proof of a larger case is excluded. The original essay mentioned additional claims, which are not relied on here as established mathematical results. P4 fixes the interval $[40,41]$. P5 fixes the stated positive-integer unit-fraction conjecture. P6 fixes the 7 December statement archive and the four targets in the original essay, not all possible related conjectures. Its successful verification may concern a proof announced before the baseline, unlike P1--P5. For all six, the original qualitative grades and the deadline are unchanged. The supplementary CSV and instructions distinguish primary results, evidence still needed, and retrospective adjudication rules. The public essay is linked at its original site commit, and a dated finite panel of the nine AlphaEvolve lower-bound records is supplied as a baseline floor, not as a complete survey of the infinite P2 domain. No outcomes are scored before evidence is available.

\section{Limitations and conclusion}
The framework is conditional on specified objectives, representations, comparison units, and available evidence. No theorem here establishes a universal resource lower bound for mathematical discovery. Case selection is purposive; the large reported computations and proofs have not been independently rebuilt for this article. The small labelled-graph experiment is a reproducible illustration, not evidence of population-level AI advantages. The evaluation rubric has not yet been subjected to inter-rater reliability testing, and the reference catalogue still needs individual prior-art adjudication. Historical timing, expert involvement, and selection effects make direct cross-project comparisons difficult. Resource measures should not be inferred from raw candidate counts, and the novelty of a technique requires literature and domain-expert assessment. The forecasts have not yet been evaluated and are neither a calibrated probabilistic model nor a claim that an anticipated result must occur.

Nevertheless, the distinctions matter. Increasing knowledge, inference, and exploration capacity can make previously impractical mathematics feasible. A successful mathematical reduction may change the amount and nature of computation altogether. Neither effect implies that every mathematical task has a quickly discoverable, resource-feasible route. Exact Ramsey numbers illustrate how finite combinatorial search and theoretical constraints interact; iterative and arithmetic conjectures illustrate different forms of global control. The contrast with RH is evidence of diversity of mechanisms, not a comparative difficulty theorem. As proof production accelerates, the ability to produce transferable insight, establish reliable verification and achieve meaningful mathematical understanding may grow in relative importance.

\paragraph{Data and reproducibility.} The supplementary archive contains the complete counting scripts and generated CSV tables, the fixed Erd\H{o}s status roster and its extraction procedure, the original dated forecast register, and templates for future evidence and attempt records. These contain no new proof claims. The full original website article is available at the immutable revision cited in \cite{site}. The data accompanying this version distinguish deterministic calculations, externally reported results and proposed future studies.

\paragraph{AI assistance.} ChatGPT substantially assisted in developing the analysis and conceptual framework through conversations with the author, proposing illustrative mathematical arguments and research protocols, finding literature, writing and revising the English text, generating verification scripts and preparing the \LaTeX{} source. The AI system is not an author. The named human author is responsible for deciding whether to submit the manuscript and for the final accuracy of its content and citations. External mathematical proofs and large-scale computations are not independently reproduced by this work. The supplementary source audit records the scope of verification and the remaining primary-document access limitations.

\end{document}